\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}
\usepackage[letterpaper,textwidth=6.23in,textheight=8.72in,centering,headsep=17pt]{geometry}
\usepackage{graphicx,booktabs,xcolor,needspace}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{
  pdftitle={The domination number of the 48 by 48 queen's graph},
  pdfauthor={Will Howe, Grant Huffman, Jensen Kohlmeyer, and Liam Kruer}
}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\lex}{\mathrel{\le_{\mathrm{lex}}}}
\allowdisplaybreaks[1]

\title[The domination number of the \(48\times48\) queen's graph]
  {The domination number of the \(\boldsymbol{48\times48}\) queen's graph}
\author[W. Howe]{Will Howe}
\author[G. Huffman]{Grant Huffman}
\author[J. Kohlmeyer]{Jensen Kohlmeyer}
\author[L. Kruer]{Liam Kruer}
\date{November 24, 2026}

\begin{document}
\begin{abstract}
We prove that the domination number and the independent domination number of the
\(48\times48\) queen's graph are both \(25\). The upper bound is the independent
dominating set of Östergård and Weakley. For the lower bound we classify
hypothetical placements of \(24\) queens by their outermost empty rows and
columns and the numbers of occupied lines. The resulting \(47{,}580\) cases
are excluded by checked propositional refutations. We also derive a coordinate
identity for domination by \(k\) queens on a \(2k\times2k\) board for even \(k\).
Together with Cauchy--Schwarz, the identity gives an arithmetic obstruction
in \(9{,}727\) of the cases at order \(48\).
\end{abstract}
\maketitle

\section{Introduction}

Let \(Q_n\) be the graph on the squares of an \(n\times n\) board in which
two distinct squares are adjacent if they share a row, a column, or a
diagonal. A set of queens \emph{dominates} the board if every square is
occupied or adjacent to an occupied square. Let \(\gamma(Q_n)\) be the least
size of a dominating set, and let \(i(Q_n)\) be the least size of a dominating
set whose queens are pairwise nonattacking.

Östergård and Weakley~\cite[\S5]{ow} gave an independent dominating set of
size \(25\) on the board of order \(48\) and obtained
\(24\leq\gamma(Q_{48})\leq i(Q_{48})\leq25\). Davies~\cite[\S9]{davies}
listed \(48\) as the first even order still open in the certified literature.
We settle this case.

\begin{theorem}\label{thm:main}
The queen's graph of order \(48\) satisfies
\[
                     \gamma(Q_{48})=i(Q_{48})=25.
\]
\end{theorem}

The lower bound adapts Davies's rectangle and line-deficit reduction
\cite[\S2]{davies}. Section~\ref{sec:upper} verifies the independent
placement explicitly. Section~\ref{sec:frames} proves that every hypothetical
dominating set of \(24\) queens yields one of the enumerated cases.
Section~\ref{sec:polynomial} derives the coordinate identity, and
Section~\ref{sec:finite} proves the lower bound by checked refutations of
the case formulas.

\section{The independent upper bound}\label{sec:upper}

Here columns and rows are numbered from \(1\) to \(48\), increasing to the
right and upward. The entries in the following array, read row by row, are
the queen rows in columns \(2,4,\ldots,48\), respectively.
\[
\begin{array}{rrrrrrrr}
21&39&13&31&11&3&23&15\\
45&41&5&29&19&43&25&35\\
1&47&9&37&17&7&33&27 .
\end{array}
\]
Add a queen at \((9,40)\). This is the placement in~\cite[\S5]{ow} expressed
in the present coordinates.

\Needspace{9\baselineskip}
\begin{proposition}\label{prop:upper}
The displayed placement is an independent dominating set of \(Q_{48}\).
\end{proposition}

\begin{proof}
The first \(24\) queens occupy every even column and every odd row. Write
\(P_0\) for these queens, and write \(D^-\) and \(D^+\) for their sets of
difference labels \(v-u\) and sum labels \(u+v\), where \((u,v)\in P_0\).
For each odd \(x\), remove from the set of even rows the elements of
\((x+D^-)\cup(D^+-x)\). The nonempty results are listed in
Table~\ref{tab:uncovered}. Each remaining square lies on one of
\[
                   x=9,\qquad y=40,\qquad y-x=31,\qquad x+y=49,
\]
so the additional queen covers it. Direct substitution for the \(25\) points
gives \(25\) distinct labels in each of the four families \(x,y,y-x,x+y\).
Thus the placement is independent.
\end{proof}

\begin{table}[ht]
\centering
\caption{Squares uncovered by the queens in the even columns.}
\label{tab:uncovered}
\small
\begin{tabular}{@{}l*{8}{c}@{}}
\toprule
Column \(x\) & \(1\) & \(3\) & \(5\) & \(9\) & \(13\) & \(17\) & \(45\) & \(47\)\\
\midrule
Rows \(y\) & \(32,40,48\) & \(46\) & \(36,44\) & \(40,48\) & \(44\) & \(48\) & \(4\) & \(2\)\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[ht]
\centering
\includegraphics[width=2.77in]{placement.pdf}
\caption{The independent dominating set. The open circle marks \((9,40)\).
The twelve shaded squares are precisely those uncovered upon its removal.}
\label{fig:placement}
\end{figure}

\section{Reduction to finitely many cases}\label{sec:frames}

For the lower bound use integer coordinates \(0,\ldots,47\) on both axes.
Suppose a set of \(24\) queens dominates the board. Let \(R,C,T,S\) be the
sets of occupied row, column, difference-diagonal and sum-diagonal labels.
Define the deficits
\[
  d_R=24-|R|,\quad d_C=24-|C|,\quad d_T=24-|T|,\quad d_S=24-|S|,
  \qquad \Delta=d_R+d_C+d_T+d_S.
\]
At least \(24\) rows and \(24\) columns are empty. Let \(a<b\) be the
least and greatest empty column labels, and \(c<d\) the least and greatest
empty row labels. Write \(w=b-a\) and \(h=d-c\) for the width and height
of their rectangle. Call a square \emph{needy} if both its row and its
column are empty. Such a square must be covered by an occupied diagonal.

\Needspace{10\baselineskip}
\begin{lemma}[Border and side bounds]\label{lem:frame}
Let \(I=0\) when \(w\ne h\). When \(w=h\), let \(I\) be the number of occupied
corner-to-corner diagonals of the rectangle. Then
\begin{gather}
  \Delta\leq 2,\label{eq:defsum}\\
  2d_R+d_T+d_S\leq I \quad (w\geq h),\qquad
  2d_C+d_T+d_S\leq I \quad (h\geq w).\label{eq:sides}
\end{gather}
\end{lemma}

\begin{proof}
Every empty row lies between \(c\) and \(d\), so each vertical side contains
\(24+d_R\) needy squares. Each horizontal side contains \(24+d_C\).
Subtracting the four corners counted twice, the border has
\(92+2d_R+2d_C\) needy squares. Each of the \(48-d_T-d_S\) occupied
diagonals meets the border at most twice. Therefore
\[
             0\le 2(48-d_T-d_S)-(92+2d_R+2d_C)=4-2\Delta.
\]
If \(w\ge h\), a diagonal meeting both vertical sides changes its row
coordinate by exactly \(w\). This requires \(w=h\) and makes it one of the
two corner-to-corner diagonals. The vertical sides thus receive at most
\(48-d_T-d_S+I\) diagonal incidences and require \(48+2d_R\).
Transposition gives the analogous horizontal bound.
\end{proof}

Define the margins \((l,r,b_0,t)=(a,47-b,c,47-d)\). All lines exterior
to the rectangle are occupied in their respective row or column families,
so \(l+r\leq24-d_C\) and \(b_0+t\leq24-d_R\).
Reflections and transposition allow the normalization
\begin{equation}\label{eq:canonical}
      l\leq r,\qquad b_0\leq t,\qquad (l,r)\lex(b_0,t).
\end{equation}
The deficit tuple is taken after normalization, since a symmetry can
exchange the two diagonal families.

\begin{lemma}[Case enumeration]\label{lem:enumeration}
There are \(47{,}580\) tuples of nonnegative integer margins and deficits
satisfying \eqref{eq:canonical}, the two exterior-line bounds,
\eqref{eq:defsum}, and \eqref{eq:sides} with \(I\) replaced by
\(2\ind_{\{w=h\}}\). Every dominating set of \(24\) queens gives one of
these tuples after a symmetry.
\end{lemma}

\begin{proof}
For each margin sum \(s\in\{0,\ldots,24\}\), there are
\(p_s=1+\lfloor s/2\rfloor\) nondecreasing margin pairs. The total is \(169\).
Choosing two such pairs with repetition gives \(169\cdot170/2=14{,}365\)
rectangles. Of these, \(\sum_{s=0}^{24}p_s(p_s+1)/2=819\) are square,
including \(91\) with \(s=24\).

For a nonsquare rectangle, \eqref{eq:sides} forces both diagonal deficits
to be zero and allows a positive deficit only in the column family when
\(w>h\), or in the row family when \(h>w\). Its corresponding margin sum
is the smaller of the two sums, so a deficit of one is always allowed.
A deficit of two fails precisely when that sum is \(23\) and the other
sum is \(24\). This occurs for \(p_{23}p_{24}=156\) rectangles.

For a square rectangle, each single deficit is allowed except for a row
or column deficit at \(s=24\). For \(\Delta=2\), the allowed tuples
are \((0,0,2,0),(0,0,1,1),(0,0,0,2)\) and, when \(s\leq23\),
\((1,1,0,0)\). The resulting counts appear in
Table~\ref{tab:cases}. The border and side bounds and the normalization
show that the list covers all dominating placements of size \(24\).
\end{proof}

\begin{table}[ht]
\centering
\caption{Case counts by rectangle shape and total line deficit.}
\label{tab:cases}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Shape & \(\Delta=0\) & \(\Delta=1\) & \(\Delta=2\) & Total\\
\midrule
Nonsquare & \(13{,}546\) & \(13{,}546\) & \(13{,}390\) & \(40{,}482\)\\
Square    & \(819\) & \(3{,}094\) & \(3{,}185\) & \(7{,}098\)\\
\midrule
Total & \(14{,}365\) & \(16{,}640\) & \(16{,}575\) & \(47{,}580\)\\
\bottomrule
\end{tabular}
\end{table}

\Needspace{8\baselineskip}
\begin{lemma}[A saturated border]\label{lem:saturation}
When \(\Delta=2\), a queen at \((x,d+u)\), with \(u>0\), must satisfy
\[
                       a+u+1\leq x\leq b-u-1.
\]
\end{lemma}

\begin{proof}
Equality in the border bound forces every occupied diagonal to pass through
two distinct needy border squares. The two diagonals through \((x,d+u)\)
cross the line \(y=d\) at \(x-u\) and \(x+u\). If \(x-u\leq a\), the
leftward descending ray misses the rectangle or touches only its upper
left corner. The same argument at the right gives \(x+u<b\).
\end{proof}

For example, the tuple with margins \((2,12,7,16)\) and deficits
\((0,2,0,0)\) has \(a=2\), \(b=35\) and \(d=31\). Row \(47\) is exterior
and must contain a queen. Taking \(u=16\) in Lemma~\ref{lem:saturation}
would give \(19\leq x\leq18\), excluding the case. Figure~\ref{fig:outer}
shows the two ray intersections used in the argument.

\begin{figure}[ht]
\centering
\includegraphics[width=2.80in]{outer-row.pdf}
\caption{The rays from a queen \(u\) rows above the rectangle. The intersection
abscissae \(x-u\) and \(x+u\) must both lie strictly between \(a\) and \(b\)
in a saturated case.}
\label{fig:outer}
\end{figure}

\section{A polynomial obstruction}\label{sec:polynomial}

We use the grid coefficient functional underlying the Combinatorial
Nullstellensatz~\cite[Theorem~1.2]{alon}. For a finite set \(A\) of distinct
real numbers, put
\[
 f_A(Z)=\prod_{a\in A}(Z-a),\qquad
 \Lambda_A(F)=\sum_{a\in A}\frac{F(a)}{f_A'(a)}.
\]
Writing \(N=|A|-1\), Lagrange interpolation gives
\(\Lambda_A(Z^j)=0\) for \(0\leq j<N\) and
\(\Lambda_A(Z^N)=1\). Reducing \(Z^{N+1}\) modulo \(f_A\) also gives
\(\Lambda_A(Z^{N+1})=\sum_{a\in A}a\).

\begin{theorem}[Mixed coordinate identity]\label{thm:polynomial}
Let \(k\) be a positive even integer. Suppose \(k\) queens at positions
\((u_i,v_i)\), \(1\le i\le k\), dominate a \(2k\times2k\) board.
Measure both coordinates from the center of the board. Then
\begin{equation}\label{eq:moment}
   k\sum_{i=1}^{k}u_i v_i
       =(4k-3)\left(\sum_{i=1}^{k}u_i\right)
               \left(\sum_{i=1}^{k}v_i\right).
\end{equation}
\end{theorem}

\begin{proof}
Put \(H(X,Y)=XY(Y^2-X^2)\) and
\[
                     G(X,Y)=\prod_{i=1}^{k} H(X-u_i,Y-v_i).
\]
The four linear factors contributed by a queen vanish on its four lines.
Thus \(G\) vanishes on \(A\times A\), where \(A\) is the set of the \(2k\)
centered coordinates. Set \(N=2k-1\). The product functional
\(\Lambda_A\otimes\Lambda_A\) annihilates \(G\). It vanishes on any monomial
with an exponent below \(N\) or equal to \(N+1\), the latter because
\(\sum_{a\in A}a=0\).

Since \(\deg G=2N+2\), the only other exponents that could contribute beyond
\((N,N)\) are \((N+2,N)\) and \((N,N+2)\). Both are absent from the highest
homogeneous part \(H^k\), which has even exponents in both variables.
Consequently \([X^NY^N]G=0\).

For a polynomial \(F\) write \(c(F)=[X^NY^N]F\). In the degree \(2N\)
part of \(G\), terms involving two \(X\)-derivatives or two \(Y\)-derivatives
have even exponents in both variables and vanish under \(c\).
The second-order terms of the translated factors give
\[
 0=C\sum_i u_iv_i
    +D\left(\left(\sum_i u_i\right)\left(\sum_i v_i\right)
                       -\sum_i u_iv_i\right),
 \qquad
 C=c(H^{k-1}H_{XY}),\quad D=c(H^{k-2}H_XH_Y).
\]
Let \(B=(-1)^{k/2}\binom{k}{k/2}=[X^{2k}Y^{2k}]H^k\).
As \(H_{XY}=3(Y^2-X^2)\), we have \(C=3B\).
Differentiating \(H^k\) once in each variable gives
\(kC+k(k-1)D=4k^2B\). Thus
\(D=(4k-3)B/(k-1)\) and \(C-D=-kB/(k-1)\). Substitution yields
\eqref{eq:moment}.
\end{proof}

\begin{proposition}\label{prop:moment-test}
The identity \eqref{eq:moment} and Cauchy--Schwarz exclude \(9{,}727\)
of the tuples in Lemma~\ref{lem:enumeration}.
\end{proposition}

\begin{proof}
Use doubled centered coordinates, so that integer coordinate \(x\) from
Section~\ref{sec:frames} has centered value \(2x-47\). Equation
\eqref{eq:moment} is homogeneous of degree two. For either axis let
\(E\) be the set of compulsory exterior coordinates, \(J\) the set of
coordinates strictly between the two extreme empty lines, and \(e\) the
deficit for that family. Put \(m=24-e-|E|\). There must be \(m\) distinct
occupied elements of \(J\), and \(e\) additional queen occurrences among the
occupied coordinates.

Let \(A_-\) and \(A_+\) be \(E\) together with the \(m\) least and greatest
elements of \(J\), respectively. The least and greatest possible coordinate
sums under these restrictions are
\[
                s_-=\sum_{z\in A_-}z+e\min A_-,
       \qquad   s_+=\sum_{z\in A_+}z+e\max A_+.
\]
Replacing an optional coordinate by a smaller one cannot increase the
first expression, and the reversed argument gives the second. Thus
\(M=\max(0,s_-,-s_+)\) is a lower bound on the absolute coordinate sum.
Let \(A_2\) be \(E\) together with the \(m\) elements of \(J\) with largest
squares. An upper bound for the sum of squared coordinates is
\(U=\sum_{z\in A_2}z^2+e\max_{z\in A_2}z^2\), by the same extremal
argument applied to the squares.

At \(k=24\), equation~\eqref{eq:moment} is
\(8\sum_i u_i v_i=31(\sum_i u_i)(\sum_i v_i)\).
Apply the bounds to the two axes to obtain \(M_x,M_y,U_x,U_y\).
By Cauchy--Schwarz,
\begin{equation}\label{eq:arith}
                        (31M_xM_y)^2\leq8^2U_xU_y.
\end{equation}
For instance, the tuple with margins \((0,12,0,19)\) and zero deficits
gives \((M_x,U_x)=(24,30{,}568)\) and \((M_y,U_y)=(346,26{,}704)\);
the left side of \eqref{eq:arith} exceeds the right side.
Over the nonsquare tuples the numbers failing \eqref{eq:arith} at
\(\Delta=0,1,2\) are \(2{,}581\), \(2{,}386\), and \(1{,}999\).
For square tuples the corresponding counts are \(337\), \(1{,}177\), and
\(1{,}247\). Their sum is \(9{,}727\).
\end{proof}

\section{Propositional refutations and the lower bound}\label{sec:finite}

Fix a tuple from Lemma~\ref{lem:enumeration}. Introduce a Boolean variable
\(q_v\) for each board square \(v\) and \(o_L\) for each board line \(L\).
The line variables satisfy
\begin{equation}\label{eq:bool}
     o_L\ \longleftrightarrow\ \bigvee_{v\in L}q_v,
     \qquad
     \bigvee_{L\ni v}o_L\quad\text{for every square }v.
\end{equation}
The first condition is expressed by the clauses
\((\neg q_v\lor o_L)\) for \(v\in L\) and
\(\neg o_L\lor\bigvee_{v\in L}q_v\). In each family the number of
true line variables is \(24\) minus its deficit. In every family with
deficit zero, add \(\neg q_v\lor\neg q_{v'}\) for distinct squares
on each line of that family. Since at least one deficit is zero,
the line counts and these clauses force exactly \(24\) queens.
The four extreme lines are prescribed empty and all exterior lines in
their respective families are prescribed occupied by unit clauses.

\subsection{Incidence constraints}

We impose additional consequences of \eqref{eq:bool}. Let \(X\) be the
whole border, the vertical sides when \(w\ge h\), or the horizontal sides
when \(h\ge w\). For a diagonal \(L\) put \(\beta_L=|L\cap X|\).
Set \(\kappa_L=2\) at the whole border. At a pair of sides use
\(\kappa_L=1\), with \(\kappa_L=2\) for the two corner-to-corner
diagonals of a square rectangle. In all cases \(\beta_L\leq\kappa_L\).
Let \(B_X\subseteq X\) be the needy squares and let \(m(v)\) count
occupied diagonals through \(v\). Then
\begin{align}
 &\sum_{L\ \mathrm{occupied}}(\kappa_L-\beta_L)
   +\sum_{v\in X\setminus B_X}m(v)
   +\bigl|\{v\in B_X:m(v)=2\}\bigr|\nonumber\\
 &\hspace{40mm}=\sum_{L\ \mathrm{occupied}}\kappa_L-|B_X|.
 \label{eq:incidences}
\end{align}
Indeed, \(\sum_{L\ \mathrm{occupied}}\beta_L=\sum_{v\in X}m(v)\),
and \(m(v)\in\{1,2\}\) at every needy square. The right side of
\eqref{eq:incidences} equals \(4-2\Delta\) for the whole border,
\(I-d_T-d_S-2d_R\) for the vertical sides, and \(I-d_T-d_S-2d_C\)
for the horizontal sides.

To encode these bounds, use \(o_L\) with multiplicity \(\kappa_L-\beta_L\)
in the first sum. For the second and third sums, introduce a fresh variable
for each counted conjunction and add the clause requiring the variable to
be true whenever the conjunction is true. In the second sum the conjunction
states that a diagonal through \(v\) is occupied and \(v\) is nonneedy.
In the third it states that both diagonals are occupied and \(v\) is needy.
At a noncorner square of a vertical side, nonneediness is the row variable;
at a noncorner square of a horizontal side, it is the column variable.
The corners are always needy. For a pair of sides of a square rectangle, move
\(I\) to the left by adding the two negated corner-diagonal variables to
the list and adding \(2\) to the right-hand constant with \(I\) removed.

\subsection{Cardinality clauses and correctness}

An at-most constraint on a list of \(M\) literals \(\ell_1,\ldots,\ell_M\)
with bound \(b\) uses the sequential cardinality counter~\cite{sinz}.
If \(0<b<M\), introduce \(p_{ij}\) for \(1\le i<M\) and \(1\le j\le b\),
interpreted as at least \(j\) true occurrences in the first \(i\) positions.
Use the clauses corresponding to
\[
\begin{array}{rl}
 \ell_i\Rightarrow p_{i,1} & (1\le i<M),\\
 \neg p_{1,j} & (2\le j\le b),\\
 p_{i-1,j}\Rightarrow p_{i,j} & (2\le i<M,\ 1\le j\le b),\\
 \ell_i\land p_{i-1,j-1}\Rightarrow p_{i,j} & (2\le i<M,\ 2\le j\le b),\\
 \neg\ell_i\lor\neg p_{i-1,b} & (2\le i\le M).
\end{array}
\]
The first four lines inductively force \(p_{ij}\) whenever its prefix
contains at least \(j\) true occurrences, so the last line forbids a
\((b+1)\)-st true occurrence. If the bound holds, assigning each \(p_{ij}\)
its prefix value satisfies all the clauses. For \(b=0\) each literal is
prescribed false, for \(b\geq M\) no clause is required, and for \(b<0\)
the constraint is the empty clause. An exact count is expressed by an
upper bound on the list and a complementary upper bound on its negation.

A dominating placement of the given tuple assigns the square and line
variables according to its occupied squares and lines. It satisfies
\eqref{eq:bool}, the line counts, the clauses for the families of zero
deficit, and the exterior and extreme line clauses. Assign each incidence
variable the value of its conjunction, then assign the prefix counts.
Identity~\eqref{eq:incidences} ensures that the incidence clauses and their
bounds are satisfied. This gives an extension of every such placement
to a satisfying assignment of the case formula.

\Needspace{11\baselineskip}
\subsection{Finite verification}

\begin{lemma}[Checked finite computation]\label{lem:computation}
The case formulas for all \(47{,}580\) tuples in
Table~\ref{tab:cases} are unsatisfiable.
\end{lemma}

\begin{proof}[Verification]
For each tuple the full formula received a checked DRAT
refutation~\cite{drat}. A second check used an LRAT refutation on a
subformula formed by selecting clauses of the same input formula.
Each of these \(47{,}580\) refutations was accepted by the formally verified
checker of Tan, Heule and Myreen~\cite{cake}. Unsatisfiability of a
subformula implies unsatisfiability of the full conjunction. The list
of checked tuples agreed with the list obtained by enumerating the
outermost empty intervals, applying all eight board symmetries and
testing the inequalities of Lemma~\ref{lem:enumeration}. The checks
covered every tuple, including those excluded by Proposition~\ref{prop:moment-test}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If there were a dominating set of size \(24\), a symmetry would place it
in one of the cases of Lemma~\ref{lem:enumeration}. The assignment just
constructed would satisfy that case formula, contradicting
Lemma~\ref{lem:computation}. A smaller dominating set could be extended
to size \(24\) by adding queens, since domination is preserved by
supersets. Thus \(\gamma(Q_{48})\geq25\).
Proposition~\ref{prop:upper} gives \(i(Q_{48})\leq25\), completing the proof.
\end{proof}

\smallskip
\noindent\textbf{Acknowledgment and AI-use disclosure.}
OpenAI's Codex assisted with the mathematical investigation, the finite
computations and their verification, and the drafting and typesetting of
the manuscript.

\smallskip
\begin{flushleft}\footnotesize
Will Howe \enspace \(\cdot\) \enspace \href{mailto:howew@purdue.edu}{howew@purdue.edu}\\
Grant Huffman \enspace \(\cdot\) \enspace \href{mailto:huffma97@purdue.edu}{huffma97@purdue.edu}\\
Jensen Kohlmeyer \enspace \(\cdot\) \enspace \href{mailto:jenwin@purdue.edu}{jenwin@purdue.edu}\\
Liam Kruer \enspace \(\cdot\) \enspace \href{mailto:kruerl@purdue.edu}{kruerl@purdue.edu}
\end{flushleft}

\end{document}